\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\usepackage{url}
\hypersetup{pdftitle={Local conformal-scale identification and a sharp noisy measurement rate from a single massive scalar response},pdfauthor={Lin Tao}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\dd}{\mathrm d}
\newcommand{\EE}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\est}{\widehat{\Omega^2}_h}
\allowdisplaybreaks[2]
\title{Local conformal-scale identification and a sharp noisy measurement rate from a single massive scalar response}
\author{Lin Tao\\[3pt]\small Independent Researcher, Shanghai, China\\\small\href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\\\small ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{December 16, 2026}
\begin{document}
\maketitle
\begin{abstract}
A known causal conformal structure does not determine the local metric scale. In four dimensions, take a prescribed flat reference metric $\eta$, unknown $g=\Omega^2\eta$, and a conformally coupled scalar of known positive mass $m$. The signed retarded response is multiplied by unknown smooth nonvanishing endpoint gains, stable across settings within one channel. Two fixed, reference-normalized probe profiles, one crossing the future light cone and one strictly inside it, give a self-normalized finite-width ratio converging to $\Omega(p)^2$. A convergent local retarded expansion provides an $O(h)$ systematic bound and accounts for the front probe's own massive tail. We further consider $N$ scalar readings with fixed positive Gaussian variance on the width-normalized response $h^2S$, allowing adaptive choices of profile and width. On a nondegenerate smooth Lipschitz class of scales and gains, the minimax root mean squared error is exactly of order $N^{-1/6}$. The lower bound uses admissible gain compensation and a localized smooth potential perturbation. An exact resolvent comparison bounds the nonlinear response difference uniformly at every allowed width, including larger widths; a sequential two-point argument then controls the full adaptive transcript. The same rate holds when both the scale and the gains are time independent. These results concern the specified profiles, gain model and noise law, not arbitrary probes, experimental precision, or inference from causal order alone.
\end{abstract}

\section{Introduction}
A conformal factor cannot be read from light-cone order alone. Scalar-field propagators and correlations provide richer geometric information: Saravani, Aslanbeigi and Kempf recover a metric from the short-distance behavior of a normalized propagator \cite{saravani}; Perche and Mart\'in-Mart\'inez develop its Lorentzian correlation-based counterpart and detector protocols \cite{perche}. A distinct issue arises if the absolute response amplitude is not known. In a conformally flat chart a massless conformally coupled retarded kernel has only a light-cone front, and its conformal endpoint factors can be absorbed into unknown gains. A known mass introduces an interior tail; its amplitude relative to the front can instead encode the scale.

We study a restricted local inverse problem, with the reference conformal geometry already given. The field equation, mass, source and receiver profiles, and ability to compare signed linear responses are specified. The gain functions are not calibrated in absolute units, but are assumed stable functions of position as the profiles change. The question is whether the scale at a directly accessible point is identified by a family of only two smeared scalar readings at each width, without knowledge of the full response distribution. The result below is affirmative. The first part constructs the probes, gives a finite-width error certificate and establishes noise conditioning and a fixed-width obstruction. The second part asks whether finite noisy measurements at several, possibly adaptive, widths can beat the single-width bias--variance order. Theorem~\ref{thm:minimax} gives a sharp minimax RMSE exponent for a smooth Lipschitz class with fixed positive Gaussian noise after response normalization. Its lower bound depends on an all-width comparison of exact retarded inverses, not on a phenomenological contrast model. The conformal covariance, Hadamard coincidence coefficient and statistical two-point method themselves are standard. Section~\ref{sec:related} situates the results relative to propagator, inverse-wave and statistical inverse-problem work.

\section{Data model and conformal reduction}\label{sec:model}
Use signature $(-,+,+,+)$ and units with $c=\hbar=1$. Let $p$ be interior to a known reference coordinate chart with $\eta=\operatorname{diag}(-1,1,1,1)$ and fixed time orientation. The physical metric is $g=\Omega^2\eta$, with $\Omega>0$ smooth. We assume a causally local retarded experiment: the causal diamonds of the probes below are contained in the chart and the measured retarded inverse coincides there with the local inverse, without returns from outside the chart or boundary reflections. This holds, for example, in a sufficiently small causally convex globally hyperbolic neighborhood in a globally hyperbolic spacetime. Convex normal coordinates alone would not justify that assumption.

The single scalar channel has known mass $m>0$ in fixed experimental units, and operator
\begin{equation}
 P_g=-\Box_g+R_g/6+m^2.
\end{equation}
The real retarded kernel $G_{g,m}^{\rm ret}$ is normalized by $P_{g,x}G_{g,m}^{\rm ret}(x,y)=\delta_g(x,y)$, with $\delta_g(x,y)=\Omega(y)^{-4}\delta^{(4)}(x-y)$. The available real, baseline-subtracted scalar response to reference profiles $f,j$ is
\begin{equation}\label{eq:model}
 S(f,j)=\langle G_{g,m}^{\rm ret}(x,y),a(x)b(y)f(x)j(y)\rangle_{\dd^4x\,\dd^4y}.
\end{equation}
The unknown $a,b$ are smooth real nonzero endpoint gains on the local neighborhood, fixed for all profiles and widths. The notation denotes the coordinate kernel paired against reference volume; physical source and receiver volume factors can be included in $a,b$. Gains need not be positive; nonvanishing and local continuity fix their signs. No physical volume or proper interval is used to normalize the profiles. The mass and reference chart must be supplied independently. This is a signed susceptibility, not a click probability: for a free field driven by a classical source it describes a linear change of the mean with a linear receiver (up to the assumed gains). The corresponding commutator response is state independent. General detector dynamics or setting-dependent transfer functions need not realize \eqref{eq:model}.

Set $D=-\Box_\eta=\partial_t^2-\Delta$, $q=m^2\Omega^2$ and let $E_q$ be the retarded inverse of $D+q$ relative to $\dd^4x$. The identities
\begin{align*}
 \Box_g\phi&=\Omega^{-2}(\Box_\eta\phi+2\Omega^{-1}\eta^{ab}\partial_a\Omega\partial_b\phi),\\
 R_g&=-6\Omega^{-3}\Box_\eta\Omega
\end{align*}
 give, by substitution,
\begin{equation}\label{eq:covariance}
 P_g(\Omega^{-1}\psi)=\Omega^{-3}(D+q)\psi,\qquad
 G_{g,m}^{\rm ret}(x,y)=\frac{E_q(x,y)}{\Omega(x)\Omega(y)}.
\end{equation}
Indeed applying $P_{g,x}$ to the proposed kernel gives $\Omega(x)^{-3}\Omega(y)^{-1}\delta^{(4)}(x-y)=\delta_g(x,y)$, and the causal cones and retarded support agree. Hence \eqref{eq:model} is precisely the pairing of $A E_q$ with $f\otimes j$, where
\begin{equation}\label{eq:gain}
 u=a/\Omega,\qquad v=b/\Omega,\qquad A(x,y)=u(x)v(y).
\end{equation}
The inverse problem is to recover $q(p)/m^2$ with $A$ unknown. Separability is used to express gain bounds conveniently, but the positive identification proof also works for a common smooth nonzero multiplier of the two endpoints.

\section{Retarded front and quantitative tail}\label{sec:tail}
Write $z=x-y$, $s(z)=(z^0)^2-|\mathbf z|^2$, and $H_+(z)=\ind_{z^0>0,\,s(z)>0}$. The massless flat retarded kernel is the positive measure
\begin{equation}\label{eq:E}
 E(z)=\frac{\ind_{z^0>0}\delta(s(z))}{2\pi}
      =\frac{\delta(z^0-|\mathbf z|)}{4\pi |\mathbf z|}.
\end{equation}
Here $DE=\delta^{(4)}$: the spatial Fourier transform of $E$ is $\ind_{t>0}\sin(|\mathbf k|t)/|\mathbf k|$, with the unit derivative jump at $t=0$. In the local region the massive kernel is of the form
\begin{equation}\label{eq:hadamard}
 E_q(x,y)=E(x-y)-\frac{H_+(x-y)}{8\pi}W(x,y).
\end{equation}
For clarity, the Hadamard normalization can be checked away from the cone vertex by the identities $Ds=8$ and $(\partial_t s)^2-|\nabla_{\mathbf x}s|^2=4s$. Applying $D$ to $H(s)W$ gives the cone term $4\delta(s)(z^a\partial_{x^a}+1)W$. Thus the standard smooth local tail satisfies $(D_x+q(x))W=0$ inside, and
\begin{equation*}
 (z^a\partial_{x^a}+1)W=q(x)\quad\text{on the nonvertex future cone}.
\end{equation*}
In this convention its leading transport coefficient is $w_0(x,y)=\int_0^1q(y+t(x-y))\,\dd t$. For a formal expansion in $s^jw_j$, the recursion is
\begin{equation*}
 (z^a\partial_{x^a}+j+2)w_{j+1}
       =-\frac{(D_x+q(x))w_j}{4(j+1)},\qquad j\ge0.
\end{equation*}
In particular the diagonal coefficient is $q(p)$ rather than the constant physical mass squared. The proof and bound next use a convergent retarded expansion, not convergence of a formal smooth Hadamard series.

\begin{lemma}[Local tail bound]\label{lem:tail}
Let a reference Euclidean ball $B$ about $p$ contain the causal diamonds of the endpoint pairs under consideration. Let $Q\ge\sup_B |q|$ and $\omega_q=\sup_B|q-q(p)|$. In the interior of the future cone, the kernel \eqref{eq:hadamard} has a locally bounded density $W$ satisfying (in particular, almost everywhere)
\begin{align}
 |W(x,y)-q(p)|&\le \omega_q+Q(e^{Qs(x-y)/4}-1),\label{eq:tailbound}\\
 |W(x,y)|&\le Qe^{Qs(x-y)/4}.\label{eq:tailmax}
\end{align}
The only singular measure in \eqref{eq:hadamard} is the direct front $E$.
\end{lemma}
\begin{proof}
Use retarded compositions $K_0=E$ and $K_n=E q K_{n-1}$, with $n$ potential insertions. The integration is over intermediate causal points; the notation is composition of kernels, not a product of two deltas at the same point. Positivity of $E$ yields the total-variation domination $|K_n|\le Q^n E^{*(n+1)}$ on the selected diamonds. For integers $k\ge2$ the flat convolution formula is
\begin{equation}\label{eq:riesz}
 E^{*k}(z)=\frac{H_+(z)s(z)^{k-2}}{2^{2k-1}\pi(k-2)!(k-1)!}.
\end{equation}
To verify the base, the two cone measures push forward under addition. The null sum of two nonzero future null vectors requires their spatial directions to agree, a product-measure-zero set; zero vectors also carry no measure. Off that set the addition map from the two smooth cones is a submersion, giving a density in the timelike interior. Lorentz invariance reduces its evaluation to $z=(T,\mathbf 0)$, $T>0$; integrating the two radial cone factors gives
\[
 (E*E)(T,\mathbf 0)=\frac1{4\pi}\int_0^\infty\delta(T-2r)\,\dd r=\frac1{8\pi}.
\]
For $k\ge3$, distributionally $D(H_+s^{k-2})=4(k-2)(k-1)H_+s^{k-3}$. The ordinary cone terms vanish by $s\delta(s)=0$; the vertex contributes no delta, as the locally bounded function and its first derivatives have vanishing boundary flux on shrinking Euclidean spheres. This can be checked by integration by parts outside a ball of radius $\epsilon$: the sphere area is $O(\epsilon^3)$ and these traces are bounded there. Retarded uniqueness and $D(E*F)=F$ then give \eqref{eq:riesz} by induction.

The series $\sum_{n\ge0}(-1)^nK_n$ converges locally as a distribution, with the terms $n\ge1$ absolutely summable in bounded density on compact diamonds by \eqref{eq:riesz}. Differentiation in distributions and $D_xK_n=q(x)K_{n-1}$ for $n\ge1$ telescope to $(D_x+q(x))E_q=\delta^{(4)}(x-y)$. Its retarded support identifies it with the inverse. Equivalently one may extend $q$ smoothly off the local diamonds and use retarded uniqueness in the causally local region. In particular, all corrections to the front are absolutely continuous.

The first correction satisfies $|K_1-q(p)E*E|\le\omega_q E*E$. Multiplying the density of the subsequent corrections by $8\pi$ bounds their combined contribution by
\[
 Q\sum_{j\ge1}\frac{(Qs/4)^j}{j!(j+1)!}\le Q(e^{Qs/4}-1).
\]
This proves both bounds, including the sign in \eqref{eq:hadamard}. It also proves the interior diagonal limit at $p$ without differentiating the tail or assuming analytic $q$.
\end{proof}

\section{Two finite-width probes}\label{sec:profiles}
Use the Euclidean norm $|\cdot|_E$ on the fixed reference chart. Choose the dimensionless bump
\begin{equation*}
 B_*(Z)=c_*\exp[-1/(1-64|Z|_E^2)]\,\ind_{|Z|_E<1/8},\qquad \int_{\R^4}B_*(Z)\,\dd Z=1,
\end{equation*}
where the value is defined as zero outside the ball. Let
\begin{align*}
 J(Y)&=B_*(Y),\quad F_F(X)=B_*(X-\ell_F),\quad F_I(X)=B_*(X-\ell_I),\\
 \ell_F&=(1,1,0,0),\qquad \ell_I=(1,0,0,0).
\end{align*}
The subscripts $F,I$ refer to the front and strictly interior settings. The physical source and receiver centers are placed using the reference chart, and their known profiles in that chart are
\begin{equation}\label{eq:profiles}
 j_h(y)=h^{-4}J((y-p)/h),\qquad f_{k,h}(x)=h^{-4}F_k((x-p)/h),\quad k=F,I.
\end{equation}
Both windows and their separation shrink together. Each profile integrates to one in reference four-volume, not physical four-volume. The source is unchanged between readings $S_F(h)=S(f_{F,h},j_h)$ and $S_I(h)=S(f_{I,h},j_h)$. The receiver changes position; in particular the gain values need not agree at the two centers.

Define known dimensionless constants
\begin{align}
 C&=\int F_F(X)J(Y)\ind_{X^0>Y^0}\delta(s(X-Y))\,\dd X\dd Y,\label{eq:C}\\
 T&=\int F_F(X)J(Y)H_+(X-Y)\,\dd X\dd Y.\label{eq:T}
\end{align}
All pairs are strictly future time ordered. The central front separation is null and nonzero; small perturbations of the centers' interior neighborhoods produce both signs of $s$. The cone is regular there and meets the positive profiles on an open patch, so $0<C<\infty$ and $0<T<1$. An ordinary coarea formula, suitable for evaluation without distributions, is
\[
 C=\int J(Y)\int_{\R^3}\frac{F_F(Y^0+|\mathbf z|,\mathbf Y+\mathbf z)}{2|\mathbf z|}\,\dd^3\mathbf z\,\dd Y,
\]
with $|\mathbf z|\ge3/4$ wherever the integrand is nonzero. For the interior setting every pair in the support closure satisfies
\begin{equation}\label{eq:margin}
 X^0-Y^0\ge3/4,\quad |\mathbf X-\mathbf Y|\le1/4,\quad
 s(X-Y)\ge1/2,\quad X^0-Y^0-|\mathbf X-\mathbf Y|\ge1/2.
\end{equation}
Thus its cone contribution is exactly zero and its full product measure has $H_+=1$. The margins in the reference chart are $h^2/2$ and $h/2$, respectively. The receiver supports are disjoint.

For both settings the causal endpoints obey $s(x-y)\le(5h/4)^2<2h^2$. Every contributing reference causal diamond is contained in $B(p,3h)$: scaled intermediate times lie in $[-1/8,9/8]$, and spatial radii are at most $1/8+5/4=11/8$ by causality from the source. Fix $h_0>0$ for which $B_0=\overline{B(p,3h_0)}$ is contained in the allowed local region.

Let $\EE_C$ and $\EE_T$ denote integration against the probability measures of \eqref{eq:C} and \eqref{eq:T} divided by $C$ and $T$. Let $\EE_I$ denote integration against the unit product density $F_I(X)J(Y)$. Put $A_h(X,Y)=A(p+hX,p+hY)$, and analogously $W_h$. Rescaling the two four-volume elements cancels the two factors $h^{-4}$ in \eqref{eq:profiles}. Since $s(hz)=h^2s(z)$, the cone measure supplies exactly $h^{-2}$, whereas the interior indicator has degree zero. Consequently the exact finite readings are
\begin{align}
 S_F(h)&=\frac{C}{2\pi h^2}\EE_C A_h-\frac{T}{8\pi}\EE_T(A_h W_h),\label{eq:front}\\
 S_I(h)&=-\frac{1}{8\pi}\EE_I(A_h W_h).\label{eq:inner}
\end{align}
The massive contribution to the front window has not been discarded. Neither reading uses another scalar channel.

\section{Identification and systematic error}\label{sec:main}
Define normalized front and tail responses and their ratio by
\begin{equation}\label{eq:est}
 D_h=\frac{2\pi h^2}{C}S_F(h),\qquad N_h=-8\pi S_I(h),\qquad
 \boxed{\est(p)=\frac{N_h}{m^2D_h}=-\frac{4C}{m^2h^2}\frac{S_I(h)}{S_F(h)}.}
\end{equation}
Let $q_0=q(p)$, $Q=\sup_{B_0}q$, $L_q=\sup_{B_0}|\nabla_E q|$ and
\begin{equation*}
 L_A=\sup_{B_0}|\nabla_E\log|u||+\sup_{B_0}|\nabla_E\log|v||.
\end{equation*}
These are finite for the fixed smooth data; a numerical error certificate requires known upper bounds, not merely their existence. Set
\begin{align}
 \rho_h&=3hL_A,& \mathcal E_h&=3hL_q+Q(e^{Qh^2/2}-1),\label{eq:params1}\\
 M_h&=Qe^{Qh^2/2},& \beta_h&=\frac{T}{4C}h^2 e^{2\rho_h}M_h.\label{eq:params2}
\end{align}
\begin{theorem}[Single-channel local scale]\label{thm:main}
Under the data and support assumptions of Sections~\ref{sec:model} and \ref{sec:profiles}, for $0<h\le h_0$ and $\beta_h<1$ the statistic \eqref{eq:est} exists and obeys
\begin{equation}\label{eq:bias}
 \boxed{\displaystyle
 |\est(p)-\Omega(p)^2|\le
 \frac{e^{2\rho_h}\mathcal E_h+q_0(e^{2\rho_h}-1)+q_0\beta_h}{m^2(1-\beta_h)}.}
\end{equation}
In particular $\est(p)\to\Omega(p)^2$ as $h\downarrow0$, with error $O(h)$ for fixed metric and gains. The right side can be made independent of the unknown $q_0$ by replacing its explicit occurrences by $Q$. If two admissible models, possibly with different fixed smooth gains, give identical pairs of readings at any sequence $h_j\downarrow0$, then their scales at $p$ coincide.
\end{theorem}
\begin{proof}
Write $A_*=A(p,p)\ne0$ and $B_h=A_h/A_*$. Smooth nonvanishing factors give $B_h>0$. Straight segments from $p$ to either endpoint remain within the ball, so the log-gradient estimate yields
\[
 e^{-\rho_h}\le B_h\le e^{\rho_h}.
\]
This bounds both the different receiver centers and variation within the windows. Lemma~\ref{lem:tail} and $s\le2h^2$ give $|W_h-q_0|\le\mathcal E_h$ and $|W_h|\le M_h$ on their respective interior supports. Let $\kappa=T/(4C)$ and put
\[
 d=\EE_C B_h,\qquad r=\kappa h^2\EE_T(B_hW_h),\qquad n=\EE_I(B_hW_h).
\]
By \eqref{eq:front}--\eqref{eq:inner}, $D_h=A_*(d-r)$ and $N_h=A_* n$. We have $d\ge e^{-\rho_h}$ and $|r|\le\kappa h^2 e^{\rho_h}M_h\le d\beta_h$, which proves
\begin{equation}\label{eq:denom}
 |D_h|\ge |A_*|e^{-\rho_h}(1-\beta_h)>0.
\end{equation}
Since $\EE_I B_h/d\in[e^{-2\rho_h},e^{2\rho_h}]$,
\[
 \frac{|n-q_0d|}{d}\le e^{2\rho_h}\mathcal E_h+q_0(e^{2\rho_h}-1).
\]
The difference of the ratio $n/(d-r)$ from $q_0$ has numerator $n-q_0d+q_0r$. Divide the preceding bounds by $1-\beta_h$ and then by $m^2$ to obtain \eqref{eq:bias}. The absolute common factor $A_*$ cancels even if negative. For fixed data $\rho_h,\mathcal E_h=O(h)$ and $\beta_h=O(h^2)$, so the denominator condition eventually holds and the error tends to zero. Equal records have equal ratios at each sufficiently small width and hence equal limits.
\end{proof}

The theorem does not require access to the full distribution of the weighted kernel. Repeating the pointwise construction at accessible points determines $g$ in the specified chart. For a nonseparable smooth nonzero common $A(x,y)$ the proof is unchanged if $\rho_h$ bounds $|\log|A_h/A_*||$ on the joint supports. No equality of the two gain integrals at fixed width is used.

\paragraph{Front contamination and normalization check.}
In raw response units the tail in the front setting is generally of order one: its value is $-TA_*q_0/(8\pi)+O(h)$. In $D_h$ it is $-\kappa h^2 A_*q_0+O(h^3)$, of relative order $h^2$ compared with the front. The systematic bound for general smooth data is $O(h)$ because of potential and gain variation; an $O(h^2)$ bound is not established for that class. For constant $q$ the convergent series in Lemma~\ref{lem:tail} sums to
\[
 W=2\sqrt q\,J_1(\sqrt{qs})/\sqrt{s}=q-q^2s/8+O(s^2),
\]
where $J_1$ is the Bessel function. For constant $A$ as well, the exact ratio is $m^2\est=\EE_I W_h/(1-\kappa h^2\EE_T W_h)$, giving
\[
 m^2\est=q+h^2 q^2\left(\kappa-\tfrac18\EE_I s(X-Y)\right)+O(h^4).
\]
This check retains both corrections. More generally the directly testable scaling in the assumed data model is
\begin{equation}\label{eq:prediction}
 S_I(h)/S_F(h)=-\frac{h^2}{4C}(q_0+O(h)).
\end{equation}
Here $h$ is a coordinate width, not a separately measured invariant distance.

\section{Measurement errors and conditioning}\label{sec:noise}
Suppose the measured readings are $\widetilde S_k=S_k+e_k$ with $|e_k|\le\varepsilon_k$, $k=F,I$. These errors can include baseline subtraction. Define $\widetilde D_h,\widetilde N_h$ by the same normalization as \eqref{eq:est}, and set $\delta_D=2\pi h^2\varepsilon_F/C$, $\delta_N=8\pi\varepsilon_I$.
\begin{proposition}[Noise certificate]\label{prop:noise}
If $|\widetilde D_h|>\delta_D$, then
\begin{equation}\label{eq:noise}
 \left|\frac{\widetilde N_h}{m^2\widetilde D_h}-\frac{N_h}{m^2D_h}\right|
 \le\frac{\delta_N+|\widetilde N_h/\widetilde D_h|\delta_D}
 {m^2(|\widetilde D_h|-\delta_D)}.
\end{equation}
Adding \eqref{eq:bias} bounds the total error. For fixed admissible data, sufficient consistency conditions on raw absolute errors are $h^2\varepsilon_F(h)\to0$ and $\varepsilon_I(h)\to0$.
\end{proposition}
\begin{proof}
Subtract the ratios using the measured ratio as reference: the numerator of their difference over $D_h$ is bounded by $\delta_N+|\widetilde N_h/\widetilde D_h|\delta_D$. The true denominator satisfies $|D_h|\ge|\widetilde D_h|-\delta_D$. This proves \eqref{eq:noise}. The limits from \eqref{eq:front}--\eqref{eq:inner} are $D_h\to A_*$ and $N_h\to A_*q_0$, both nonzero. The sufficient conditions make both normalized errors vanish and ensure the measured denominator condition eventually.
\end{proof}
The noise inequality uses observed quantities and certified error bars. If those bars are probabilistic, the bound holds on their joint coverage event. It assumes neither independence nor a sampling law. For relative error bounds $|e_F|\le\delta_F|S_F|$, $|e_I|\le\delta_I|S_I|$ with $\delta_F<1$, the ratio's relative error is at most $(\delta_I+\delta_F)/(1-\delta_F)$ whenever the true ratio is nonzero. Indeed the true ratio is multiplied by $(1+e_I/S_I)/(1+e_F/S_F)$.

The factor $h^{-2}$ in \eqref{eq:est} amplifies absolute errors in the raw ratio $S_I/S_F$. But $S_F\sim CA_* /(2\pi h^2)$ while $S_I\to-A_*q_0/(8\pi)$, so it does not impose $o(h^2)$ relative precision on the front measurement. Instead the tail must itself be resolved: fixed nonzero absolute tail uncertainty need not shrink at all in the estimate. Unknown arbitrarily small $|A_*|$ precludes a uniform noise tolerance across all nonzero gains. Known common amplitude rescalings cancel in the exact estimator but can change the available dynamic range and the raw noise.

\paragraph{Support fidelity.}
The strict interior margin in \eqref{eq:margin} is essential. If each actual support is displaced from its nominal support by at most $h/16$ in reference Euclidean norm, the time-minus-radius margin decreases by at most $4(h/16)$ and remains at least $h/4$. This checks only interior separation, not the actual cone shape constant of the front setting. When actual profiles are known, their actual normalization and shape factors must be used and the support estimates updated. An inner scaled profile with unintended nonnegative cone mass $C_{I,h}$ has an additional term in $N_h$ of $-4h^{-2}C_{I,h}$ times its cone-averaged gain. For bounded gains near the diagonal this term is $o(1)$ if $C_{I,h}=o(h^2)$, with the other consistency assumptions intact. Uncontrolled cone leakage cannot be regarded as a smooth gain variation. No model of profile errors, saturation or finite-amplitude limitations is supplied here.

\section{Sharp minimax rate for noisy normalized readings}\label{sec:minimax}

The deterministic error estimate does not itself exclude an estimator that uses several widths, perhaps adaptively, to achieve a better uniform rate. We now specify a statistical observation law and prove a matching lower bound for the exact retarded forward map. Throughout this section the two profiles in \eqref{eq:profiles} are fixed; $p,m,h_0$ and the reference chart are fixed as well.

\subsection{Parameter class and experiment}
Write $\theta=\Omega^2$. Let $\mathcal P$ be the class of smooth triples $(\theta,a,b)$ on a neighborhood of $B_0$, subject on $B_0$ to the fixed bounds
\begin{align}
 0<\theta_-\le\theta\le\theta_+<\infty,&\qquad \operatorname{Lip}_E(\theta)\le L_\theta,\label{eq:theta-class}\\
 0<a_-\le |a|\le a_+<\infty,&\qquad \operatorname{Lip}_E(a)\le L_a,\label{eq:a-class}\\
 0<b_-\le |b|\le b_+<\infty,&\qquad \operatorname{Lip}_E(b)\le L_b.\label{eq:b-class}
\end{align}
All three value intervals have nonempty interior and all three Lipschitz budgets are strictly positive. These bounds are class parameters available to the estimator, not calibrations of the actual functions. No uniform bound on second or higher derivatives is assumed. The gains are the physical endpoint functions in \eqref{eq:model}, not separately chosen for each action. The class is understood with the causal locality condition of Section~\ref{sec:model}; in particular it admits the constant-plus-bump conformal metrics and gains constructed below, which can also be realized on all of reference Minkowski space.

An action is $(k,h)\in\mathcal A=\{F,I\}\times(0,h_0]$. At step $i$, a policy $\pi$ selects $A_i=(k_i,h_i)$ using its previous actions and readings and parameter-independent randomization. One reading costs one unit of the total budget $N$. The observation is
\begin{equation}\label{eq:gaussian}
 Y_i=\mu_{k_i}(h_i)+\xi_i,\qquad \mu_k(h)=h^2S_k(h),\qquad
 \xi_i\stackrel{\rm iid}{\sim}\mathcal N(0,\sigma^2),\quad 0<\sigma^2<\infty.
\end{equation}
The innovations are independent of past data and of policy randomization. The known variance is fixed \emph{after} the indicated normalization, not on raw $S_k$. There is no freedom to change profile shapes, target, relative centers, source amplitude scaling, or obtain multiple scalar observations at one unit of cost. In this experiment define
\begin{equation}\label{eq:rmse}
 \mathcal R_N=\inf_{\pi,\widehat\theta}\ \sup_{P\in\mathcal P}
 \big(\EE_P^\pi[(\widehat\theta-\theta(p))^2]\big)^{1/2},
\end{equation}
where the infimum includes all measurable adaptive/randomized policies with at most $N$ readings and all estimators of the single point value from their full transcripts.

\begin{theorem}[Fixed-profile adaptive minimax rate]\label{thm:minimax}
In the experiment \eqref{eq:gaussian}, on the nondegenerate class \eqref{eq:theta-class}--\eqref{eq:b-class}, there are constants $c_1,c_2>0$ and $N_0$ depending only on the fixed experiment and class parameters such that
\begin{equation}\label{eq:rate}
 \boxed{\displaystyle c_1N^{-1/6}\le \mathcal R_N\le c_2N^{-1/6}\qquad(N\ge N_0).}
\end{equation}
The upper order is attained by a nonadaptive allocation at one width. The lower order holds for every adaptive choice of either profile and every allowed width, including widths that do not shrink with $N$.
\end{theorem}
We establish the upper and lower bounds separately. The nonlinear retarded response comparison in Lemma~\ref{lem:all-scales} is the key to the uniform lower bound.

\subsection{Uniform upper bound with a guarded ratio}
Let $Q=m^2\theta_+$, $L_q=m^2L_\theta$, and $M=Q\exp(Qh_0^2/2)$. By Lemma~\ref{lem:tail} and the causal diamond bounds, on both interior supports
\begin{equation}\label{eq:uniform-tail}
 |W_h|\le M,\qquad |W_h-q(p)|\le 3hL_q+Q(e^{Qh^2/2}-1)\le K_W h
\end{equation}
for a fixed finite $K_W$ (for instance $3L_q+Q^2h_0e^{Qh_0^2/2}/2$). The effective gains in \eqref{eq:gain} satisfy
\[
 |u|\le a_+/\sqrt{\theta_-},\qquad
 \operatorname{Lip}_E(u)\le L_a/\sqrt{\theta_-}+a_+L_\theta/(2\theta_-^{3/2}),
\]
and analogously for $v$ with $b$ in place of $a$. Therefore $|A_h-A_*|\le K_A h$ uniformly on all supports, with $A_*=u(p)v(p)$ and $|A_*|\ge A_{\min}=a_-b_-/\theta_+>0$. Indeed each endpoint is within $3h$ of $p$, and one can bound the product difference by $3h(\|u\|_\infty\operatorname{Lip}_E(v)+\|v\|_\infty\operatorname{Lip}_E(u))$. This estimate includes the change of receiver center and the difference between cone and interior averaging.

In the notation of \eqref{eq:est}, $D_h=(2\pi/C)\mu_F(h)$ and $N_h=-8\pi h^{-2}\mu_I(h)$ (the subscripted $N_h$ is a deterministic response, not the sample budget $N$). Equations~\eqref{eq:front}--\eqref{eq:inner} give exactly
\begin{align*}
 D_h&=\EE_C A_h-\frac{T}{4C}h^2\EE_T(A_hW_h),\\
 N_h&=\EE_I(A_hW_h).
\end{align*}
Using \eqref{eq:uniform-tail}, $D_h=A_*+O(h)$ and $N_h=A_*q(p)+O(h)$ uniformly. The front-tail term in $D_h$ is bounded by a constant times $h^2$; it is not removed from the observations. Thus there are fixed $h_1\in(0,h_0]$, $d_*=A_{\min}/2>0$, and $K<\infty$ such that for $h\le h_1$,
\begin{equation}\label{eq:uniform-denom}
 |D_h|\ge d_*,\qquad |N_h-m^2\theta(p)D_h|\le Kh.
\end{equation}
For example choose $h_1$ sufficiently small using the class-uniform bound on $|D_h-A_*|$.

Take $n_F=\lfloor N/2\rfloor$, $n_I=N-n_F$, $N\ge2$, independent readings at a common $h\le h_1$. From their means $\bar Y_F,\bar Y_I$, set $\widehat D=(2\pi/C)\bar Y_F$, $\widehat U=-8\pi h^{-2}\bar Y_I$. Their centered errors $e_D=\widehat D-D_h$ and $e_U=\widehat U-N_h$ have variances
\begin{equation}\label{eq:variances}
 \EE e_D^2=(2\pi/C)^2\sigma^2/n_F,\qquad
 \EE e_U^2=(8\pi)^2\sigma^2/(n_Ih^4).
\end{equation}
The factor $h^{-4}$ in tail variance follows from the true observation law; it is not a separate assumed noise model for a ratio. A raw Gaussian ratio can have infinite squared risk. Instead project $\widehat U/(m^2\widehat D)$ onto $[\theta_-,\theta_+]$ when $|\widehat D|\ge d_*/2$, and return the interval midpoint otherwise. On $G=\{|e_D|\le d_*/2\}$ the denominator is separated and projection cannot increase the error, so
\[
 |\widehat\theta_h-\theta(p)|\le \frac{2}{m^2d_*}
 \big(Kh+|e_U|+m^2\theta_+|e_D|\big).
\]
On $G^c$ the error is at most $\theta_+-\theta_-$, and $\mathbb P(G^c)\le 4\EE e_D^2/d_*^2$. Squaring the bound on $G$, applying $(x+y+z)^2\le3(x^2+y^2+z^2)$ and \eqref{eq:variances}, and using $n_F,n_I\ge N/3$ yields
\begin{equation}\label{eq:risk-upper}
 \sup_{P\in\mathcal P}\EE_P[(\widehat\theta_h-\theta(p))^2]
 \le K_1h^2+K_2\frac{\sigma^2}{Nh^4}+K_3\frac{\sigma^2}{N}.
\end{equation}
Here the fixed constants include the denominator-failure contribution. At $h=h_1N^{-1/6}$, the right side is $O(N^{-1/3})$ with fixed positive $\sigma$. This proves the upper half of \eqref{eq:rate} with exactly $N$ scalar observations.

\subsection{A compensated, smooth two-point submodel}
The lower bound must use a single pair of models for the entire action space, not gains tuned separately to each width. Choose constants $\theta_c,a_c,b_c$ strictly inside their positive value intervals, and set
\[
 \psi(Z)=\exp[1-1/(1-|Z|_E^2)]\ind_{|Z|_E<1},
\]
with value zero outside the open unit ball. This is smooth, $0\le\psi\le1$, $\psi(0)=1$, and $L_\psi=\sup|\nabla_E\psi|<\infty$. For a reference length $\delta>0$ define the baseline $P_0=(\theta_c,a_c,b_c)$ and the alternative $P_\delta$ by
\begin{align}
 \theta_\delta(z)&=\theta_c+\lambda\delta\,\psi((z-p)/\delta),\label{eq:bump}\\
 a_\delta(z)&=a_c\sqrt{\theta_\delta(z)/\theta_c},\qquad
 b_\delta(z)=b_c\sqrt{\theta_\delta(z)/\theta_c}.\label{eq:compensate}
\end{align}
Fix $\lambda>0$ small enough that $\lambda L_\psi\le L_\theta$, $a_c\lambda L_\psi/(2\theta_c)\le L_a$, and $b_c\lambda L_\psi/(2\theta_c)\le L_b$. These are valid derivative bounds since $\theta_\delta\ge\theta_c$. The interior value margins then give a fixed $\delta_0\in(0,h_0]$ for which the alternatives are in $\mathcal P$ for every $0<\delta\le\delta_0$. Both models are smooth and positive with the same physical mass and conformal cones. Only first derivative bounds are uniform, as allowed by the class. The perturbation is localized in spacetime, not merely in space, and the target separation is exactly $\lambda\delta$.

By \eqref{eq:gain} and \eqref{eq:compensate}, the effective endpoint functions in both models are the constants $a_c/\sqrt{\theta_c}$ and $b_c/\sqrt{\theta_c}$. Their product is $A_c=a_cb_c/\theta_c$. This is an admissible change of the physical nuisance functions between hypotheses: within either hypothesis the same functions apply to every action. In particular, it cancels the full direct cone difference, not just its leading asymptote. All remaining differences come from the actual reference potentials $q_c=m^2\theta_c$ and $q_\delta=q_c+r_\delta$, where
\begin{equation}\label{eq:rdelta}
 r_\delta(z)=m^2\lambda\delta\,\psi((z-p)/\delta),\qquad
 \|r_\delta\|_\infty\le m^2\lambda\delta,\quad
 \supp r_\delta\subset\overline B(p,\delta).
\end{equation}
No surrogate regression contrast is used to define these models.

\subsection{Exact response comparison at every width}
\begin{lemma}[All-width modulus for the two-point submodel]\label{lem:all-scales}
There is a fixed $K_L<\infty$ such that for $k=F,I$, $0<\delta\le\delta_0$, and every $0<h\le h_0$,
\begin{equation}\label{eq:all-scales}
 \boxed{\displaystyle
 |\mu_k(h;P_\delta)-\mu_k(h;P_0)|
 \le K_L\delta\min\{h^2,\delta^4/h^2\}\le K_L\delta^3.}
\end{equation}
\end{lemma}
\begin{proof}
Let $E_c$ and $E_\delta$ denote the retarded inverses of $D+q_c$ and $D+q_\delta$, respectively; neither is the massless kernel $E$ in \eqref{eq:E}. On smooth compactly supported sources the exact retarded resolvent identity is
\begin{equation}\label{eq:resolvent}
 E_\delta-E_c=-E_\delta r_\delta E_c.
\end{equation}
Applying $D+q_\delta$ to both sides proves the equality by retarded uniqueness. The product $r_\delta E_c j_h$ is smooth and compactly supported. This is an identity of full inverses, not a Born approximation. Define the two actual propagated test functions
\begin{align*}
 V_h(z)&=(E_c j_h)(z)=\int E_c(z,y)j_h(y)\,\dd^4y,\\
 U_{k,h}(z)&=(E_\delta^* f_{k,h})(z)=\int f_{k,h}(x)E_\delta(x,z)\,\dd^4x.
\end{align*}
They are smooth; the adjoint is the advanced inverse of the formally self-adjoint reference operator. By exact gain compensation and \eqref{eq:resolvent},
\begin{equation}\label{eq:paired-resolvent}
 \mu_k(h;P_\delta)-\mu_k(h;P_0)
 =-A_c h^2\int U_{k,h}(z)r_\delta(z)V_h(z)\,\dd^4z.
\end{equation}
Both cone measures have already been smeared in this formula.

\emph{Causal support.} The product $U_{k,h}V_h$ vanishes outside
\[
 J^+(\supp j_h)\cap J^-(\supp f_{k,h}).
\]
For each $z$ in this intersection there are endpoints $y,x$ in the source and receiver supports with $y\preceq z\preceq x$. The time coordinate of $z$ relative to $p$ lies between $-h/8$ and $9h/8$; its spatial radius is at most $h/8+5h/4=11h/8$. In particular the intersection is contained in $B(p,3h)$. All nonzero causal legs entering either smeared wave at such a $z$ have time length at most $5h/4$ and lie in an original endpoint diamond (combine the leg with a causal endpoint on the other side). Thus each leg has $0\le s\le2h^2$, and its intervening diamond is in $B_0$. The same bound $Q$ on both potentials and the tail bound $M$ in \eqref{eq:uniform-tail} apply throughout, even for $h=h_0$.

\emph{Smeared wave estimates.} By the positive massless cone formula \eqref{eq:E}, the spatial integral of $E(t,\mathbf w)$ is $t$ for $t>0$. Hence the direct part of $V_h$ on the intersection is at most
\[
 \|J\|_\infty h^{-4}\int_0^{5h/4}t\,\dd t
 =\frac{25}{32}\|J\|_\infty h^{-2}.
\]
The absolute tail contribution is at most $M/(8\pi)$ by the unit integral of $j_h$. Reversing the time leg for the advanced receiver gives the same radial integral with $\|F_k\|_\infty$ in place of $\|J\|_\infty$ and the same unit-volume tail bound. Therefore
\begin{align}
 |V_h(z)|&\le B_J h^{-2},& B_J&=\tfrac{25}{32}\|J\|_\infty+Mh_0^2/(8\pi),\label{eq:wave-J}\\
 |U_{k,h}(z)|&\le B_F h^{-2},& B_F&=\tfrac{25}{32}\max_k\|F_k\|_\infty+Mh_0^2/(8\pi).\label{eq:wave-F}
\end{align}
In particular the null vertex causes no divergence in these integrals, and no pointwise bound on a cone delta is being assumed. The constants depend on the potentials only through their uniform value bound, not their derivatives.

\emph{Four-volume bound.} In \eqref{eq:paired-resolvent} the integration is confined also to $B(p,\delta)$ by \eqref{eq:rdelta}. Its coordinate volume is at most $81v_4\min(h^4,\delta^4)$, where $v_4=\pi^2/2$ is the reference Euclidean unit four-ball volume. This is a bound on the integration variable in the transformed PDE, not known physical volume data. Insert \eqref{eq:rdelta}, \eqref{eq:wave-J} and \eqref{eq:wave-F} into \eqref{eq:paired-resolvent}:
\begin{align*}
 |\Delta\mu_k(h)|&\le |A_c|h^2 B_JB_Fh^{-4}\,m^2\lambda\delta\,81v_4\min(h^4,\delta^4)\\
 &=K_L\delta\min(h^2,\delta^4/h^2),
\end{align*}
with $K_L=81v_4|A_c|B_JB_Fm^2\lambda$. If $h\le\delta$ the bound is at most $K_L\delta h^2\le K_L\delta^3$; if $h\ge\delta$ it is at most $K_L\delta^5/h^2\le K_L\delta^3$. This proves both branches for the entire allowed range.
\end{proof}

The second branch is essential: a small-width Taylor or bias calculation alone would not control information obtained at larger widths. The exact localized interaction estimate accounts for the full massive response of both profiles, including the front's own tail. It is not based on a linearized proxy for the inverse problem.

\subsection{Adaptive transcript information and minimax lower bound}
Fix any admissible policy and estimator. A stopped policy can be padded to $N$ readings which the estimator ignores. Write $\mathbb P_0^\pi$ and $\mathbb P_\delta^\pi$ for the full transcript laws, including independent randomization. Conditional on the same past transcript, the action kernel of the policy is identical under both hypotheses. It cancels in the likelihood ratio. The Gaussian conditional densities are strictly positive and have the same variance, so iterating the action and observation kernels, even for a continuum of widths, yields the exact KL chain rule
\begin{align}
 D_{\rm KL}(\mathbb P_0^\pi\|\mathbb P_\delta^\pi)
 &=\sum_{i=1}^N\EE_0^\pi\left[\frac{(\mu_{k_i}(h_i;P_0)-\mu_{k_i}(h_i;P_\delta))^2}{2\sigma^2}\right]\notag\\
 &\le \frac{NK_L^2\delta^6}{2\sigma^2}.\label{eq:adaptive-kl}
\end{align}
Indeed the Radon--Nikodym derivative is the product of the Gaussian density ratios at the actions actually selected, and conditional expectation of each log ratio gives the displayed divergence. The inequality uses Lemma~\ref{lem:all-scales} uniformly over the possible actions, without conditioning on the action sequence as if it were fixed in advance. The same bound holds in the reverse direction.

Choose a fixed $d>0$ such that $d\le\delta_0$ and $K_Ld^3\le\sigma/2$, and let $\delta_N=dN^{-1/6}$. These two models lie in the same fixed class at every $N$ and do not depend on the policy. By \eqref{eq:adaptive-kl}, the divergence is at most $1/8$. Pinsker's inequality gives total variation (the supremum of probability differences over events) at most $1/4$. For any estimator, test between the two models by selecting the closer target value, with an arbitrary tie rule. On an error the squared loss is at least $(\lambda\delta_N)^2/4$. The sum of the two testing error probabilities is at least $1-\operatorname{TV}(\mathbb P_0^\pi,\mathbb P_{\delta_N}^\pi)$. It follows that
\begin{equation}\label{eq:risk-lower}
 \max_{P\in\{P_0,P_{\delta_N}\}}\EE_P^\pi[(\widehat\theta-\theta(p))^2]
 \ge\frac{\lambda^2\delta_N^2}{8}(1-\operatorname{TV})
 \ge\frac{3\lambda^2d^2}{32}N^{-1/3}.
\end{equation}
Taking the infimum over all policies and estimators proves the lower half of Theorem~\ref{thm:minimax}, and \eqref{eq:risk-upper} completes its proof. In fact the bounded KL divergences in both directions imply mutual contiguity along any sequence of policies: applying data processing to an event with probability tending to zero, the binary KL lower bound forces its probability under the other model to tend to zero as well. The quantitative total-variation bound is sufficient for the risk conclusion.

\begin{corollary}[Static scales and gains]\label{cor:static}
The rate in \eqref{eq:rate} also holds if $\theta,a,b$ are all required to be time independent in the reference chart.
\end{corollary}
\begin{proof}
The upper bound restricts to this subclass. In \eqref{eq:bump} replace the bump by $\psi(0,(\mathbf z-\mathbf p)/\delta)$ and keep \eqref{eq:compensate}. The same derivative budgets, target separation and exact front cancellation hold. Although $r_\delta$ now extends through all times, the retarded identity on the probe region is unchanged: one can multiply the perturbation by a smooth time cutoff equal to one throughout $[p^0-h_0/8,p^0+9h_0/8]$ when evaluating the inverses. This leaves every contributing diamond unchanged by finite propagation. The hypotheses themselves remain static.

The time projection of the interaction region has length at most $5h/4$. Its spatial sections lie in balls about $\mathbf p$ of radii $\delta$ and $11h/8$ simultaneously. Thus its four-volume is at most $(5h/4)(4\pi/3)\min(\delta,11h/8)^3$. Applying \eqref{eq:wave-J}--\eqref{eq:wave-F} in \eqref{eq:paired-resolvent} now gives, for a uniform constant $K_s$,
\[
 |\Delta\mu_k(h)|\le K_s\delta\min\{h^2,\delta^3/h\}\le K_s\delta^3.
\]
The second branch decays more slowly than in \eqref{eq:all-scales}, but the maximum of the bound remains at $h=\delta$. Using $K_s$ in place of $K_L$ in \eqref{eq:adaptive-kl} and in the choice of $d$ proves the lower bound.
\end{proof}

\paragraph{Scope of the rate.}
The statement is uniform over smooth functions with only the specified first-order budgets. The lower alternatives vary with $N$; they do not preclude faster pointwise rates at more regular fixed truths. Extra uniform derivative bounds, known physical gains or class constraints preventing \eqref{eq:compensate} require separate analysis. The fixed-width ambiguity in Proposition~\ref{prop:fixed} below pertains to a larger smooth class without uniform first-order budgets and is not the statistical lower bound. A class with bounds on effective gains instead of physical gains admits the same proof when it contains interior constant effective gains and the scale bumps; the stipulated physical convention above is the main result. The exponent does not apply unchanged to arbitrary measurement profiles, variable amplification, extra observables, or unrestricted probe design. In particular, fixed noise variance on raw $S_k$ would not incur the same $h^{-4}$ variance term in \eqref{eq:risk-upper}. The theorem concerns fixed $\sigma>0$ as $N\to\infty$ and supplies neither a sharp prefactor nor a joint noise/width optimality theorem. It is not a prediction of detector noise, achievable laboratory precision, or quantum-limited sensitivity.

\section{Limits and exact negative controls}\label{sec:limits}
\begin{proposition}[Ambiguity at a single fixed width]\label{prop:fixed}
For any two distinct positive constants $q_1,q_2$ and a sufficiently small fixed $h_*>0$, there exist two different constant conformal scales $\Omega_i=\sqrt{q_i}/m$ with admissible smooth nonvanishing endpoint gains yielding exactly the same two readings at $h_*$. Thus smoothness alone cannot guarantee a vanishing uniform point-error bound over the unrestricted class at one prescribed width.
\end{proposition}
\begin{proof}
Let $M_{i,k}$ be the unit-effective-gain response for constant $q_i$ at width $h_*$, $k=F,I$. By \eqref{eq:front}--\eqref{eq:inner} and Lemma~\ref{lem:tail}, $M_{i,F}>0$ and $M_{i,I}<0$ for sufficiently small widths. In model 1 take $A=1$. Set $v=1$ in model 2, and choose a positive smooth receiver function $u$ equal to $c_k=M_{1,k}/M_{2,k}>0$ on the closed support of $f_{k,h_*}$. Since the receiver supports are disjoint, take smooth cutoffs with disjoint supports, equal to one on the respective closed probe supports, and exponentiate their linear combination with coefficients $\log c_k$. Then the second model gives $S_{2,k}=c_kM_{2,k}=M_{1,k}$ exactly. The physical gains $a=\Omega_2 u$ and $b=\Omega_2$ are admissible. The gain constructed here may depend on the selected $h_*$; it is one fixed smooth function within that experiment, not a window label. At each sufficiently small prescribed width the two scales have the same data but differ by a fixed nonzero amount, so any estimator of the point scale has error at least half that difference on one of the two models. This is not a counterexample to Theorem~\ref{thm:main}, which keeps gains fixed along the shrinking family.
\end{proof}

If the front and interior settings instead have independently unknown effective gains $A_F,A_I$, with no common diagonal value, the limiting normalized ratio is $q_0 A_I(p,p)/A_F(p,p)$ before division by $m^2$. Arbitrary width-dependent gains can likewise match records across widths. This is a failure of the stipulated comparison without within-channel stability, not a no-go theorem for richer data under other constraints.

For the massless conformally coupled field, $q=0$ and the weighted kernel is $A E$. Every smooth positive replacement $\Omega'$ can be absorbed by $a'=a\Omega'/\Omega$, $b'=b\Omega'/\Omega$, so even the entire massless record is ambiguous. If the mass is not known, the constant rescaling $\Omega'=c\Omega$, $m'=m/c$, $a'=ca$, $b'=cb$ for $c>0$ leaves $A$ and $q$, hence the entire weighted massive response, unchanged. These symmetries identify the role of the known mass and of the gain model.

\paragraph{Full distribution versus two readings.}
For comparison, if the entire weighted massive kernel is known near $(p,p)$, equality of such kernels implies equality of their singular cone measures and absolutely continuous interior densities, by uniqueness of the Lebesgue decomposition in reference product volume. The front coefficient is $A$ on the nonvertex cone, determined almost everywhere there, and hence everywhere on its local patches by continuity. The cone limit fixes $A_*$. The interior diagonal limit from Lemma~\ref{lem:tail} fixes $A_*q_0$ (one may approach through a full-measure set). Thus the full distribution determines $q_0$ when $A_*\ne0$. All tensor-product test responses determine that distribution by density. This full-data argument is the standard local coefficient mechanism, not a claim of new global inverse uniqueness. Theorem~\ref{thm:main} makes it quantitative for two explicit finite measurements per shrinking width, without division of distributions.

\section{Matched two-channel comparison}\label{sec:two}
If a massless and a massive channel have exactly the same effective gain $A$, use the front profile in \eqref{eq:profiles} for both. Writing $S_0,S_m$ for these responses gives
\[
 S_0=\frac{C}{2\pi h^2}\EE_C A_h,\qquad S_m-S_0=-\frac{T}{8\pi}\EE_T(A_hW_h).
\]
Their shared front cancels exactly even for variable gains. The corresponding ratio is
\begin{equation*}
 \widehat{\Omega^2}_{h,\rm two}=\frac{4C}{m^2Th^2}(1-S_m/S_0).
\end{equation*}
It has bias bounded by $[e^{2\rho_h}\mathcal E_h+q_0(e^{2\rho_h}-1)]/m^2$: apply the same average estimates as in Theorem~\ref{thm:main} but with $\EE_T$ in the numerator and no $r$ in the denominator. For independent error bars proportional to the leading front, the worst-case difference error after normalization scales as $h^{-2}$ times the relative error, requiring $o(h^2)$ relative precision for consistency by direct subtraction. Correlated errors can cancel, so this is not a universal noise lower bound. If the massive gain equals $cA$ for an unknown constant $c\ne1$, the statistic has an extra spurious term $4C(1-c)/(m^2Th^2)$ and a rescaled tail. Independent channel gains therefore obstruct this particular cross-channel calibration, not the single-channel construction, which directly uses its own front and strictly interior tail. The latter needs an additional receiver placement, so the conditioning comparison is conditional on the specified measurement models rather than an experimental performance ranking.

\section{Relation to prior results and scope}\label{sec:related}
The metric-from-propagator approach of Saravani, Aslanbeigi and Kempf \cite[Sec.~II]{saravani} and the detector-correlation approach of Perche and Mart\'in-Mart\'inez \cite[Secs.~II.3--IV]{perche} already establish that a single field can encode geometric information, including metric scale. Their short-distance metric formulas use the normalization of the correlator; in four dimensions an unknown overall multiplier changes its inverse leading coefficient. Perche and Mart\'in-Mart\'inez also treat finite smearing. Our data are instead signed retarded responses with an explicitly unknown endpoint multiplier. We assume the conformal chart and known mass and compare a regular tail to the singular front through two finite smearing operations. The use of one field and the propagation of a massive tail are not themselves contributions of this paper.

Kurylev, Lassas and Uhlmann \cite[Thms.~1.2, 1.5]{klu} recover conformal geometry from earliest light observations or a nonlinear source-to-solution map, and obtain stronger metric identification in additional settings. Those inverse problems can recover geometry in unknown regions; here the reference chart is known and the target point is accessible. In the reduced variable $q$, the linear potential-recovery results of Feizmohammadi and Kian \cite[Thm.~1]{fk} and Filippas, Oksanen and Sarkkinen \cite[Thms.~1.3--1.4]{fos} are also close. The former uses one designed source but observes a solution restriction rather than one scalar; the latter uses a source-to-solution map to obtain light-ray integrals of a matrix potential and proves recovery under stationary geometric hypotheses. Neither result is a substitute for the unknown-gain two-reading model. Their reach is substantially stronger than the present pointwise statement. Mass-sensitive detector coherence \cite{kollas} and smeared detector communication via field response \cite{lapponi} are further relevant operational precedents with distinct readouts and objectives.

Recent wave-equation results provide further context for the noisy inverse problem. Bhardwaj and Vashisth \cite{bv} study point-source/receiver time traces for spatial matrix potentials, with additional assumptions for uniqueness. Busch, Lassas, Oksanen and Salo \cite{blos} show severe instability for recovery of a stationary potential from a restricted source-to-solution map with an obstacle. Neither the continuous trace nor the operator-norm observation resource is the scalar-readout budget considered here. Chen, Hu and Li \cite{chl} address partial-boundary coefficient inversion and data-driven regularization. Localized minimax alternatives in linear statistical inverse problems are studied by Pohlmann, Werner and Munk \cite{pwm}; their Gaussian white-noise model has a known linear forward operator. The present statistical proof instead uses a nonlinear retarded inverse with nuisance gains and sequential choices of scale. The resolvent identity, localized alternatives and sequential information argument are established techniques; Lemma~\ref{lem:all-scales} supplies the specific all-width modulus for this experimental model.

The contributions are the finite-window single-channel self-normalization with explicit support and error control (Theorem~\ref{thm:main}, Proposition~\ref{prop:noise}), its precise fixed-width limitation (Proposition~\ref{prop:fixed}), and the matched adaptive minimax exponent (Theorem~\ref{thm:minimax}). The comparisons above concern differences in data and targets. This comparison is targeted, not an exhaustive priority claim. There is no claim of optimal window shapes, minimal number of readings, sharp risk constant, or improved physical detector sensitivity.

\section{Conclusion}
With a known flat conformal representative and a known nonzero mass, an unknown common smooth endpoint amplitude does not obstruct pointwise identification by the specified two-window massive response. The front's singular scaling supplies normalization, and the regular interior tail supplies the scale. The proof includes the nonzero massive front-window tail and does not use a second channel. The finite-width estimate is conditional on upper bounds for local variation and potential; the noise certificate is conditional on error bars and a separated denominator. Without such information smoothness gives asymptotic rather than uniform finite-resolution accuracy. The reference chart, mass calibration, signed readout and within-channel stability are substantive input. Neither bare causal records nor generic detector probabilities provide them. Under the additional nondegenerate class and normalized Gaussian observation law, Theorem~\ref{thm:minimax} strengthens identification to the sharp uniform RMSE order $N^{-1/6}$ even when all allowed widths can be selected adaptively. The proof keeps the actual endpoint compensation and retarded forward map, and bounds information from widths larger as well as smaller than the perturbation. Corollary~\ref{cor:static} shows that temporal variation is unnecessary for the lower bound. This optimality is limited to the two fixed profiles and one scalar reading per unit budget. Practical realization, alternative noise laws, arbitrary probe design, other field equations and inaccessible regions remain outside the result.

\paragraph{Reproducibility.}
All probe functions and constants are specified by \eqref{eq:profiles}--\eqref{eq:T}; the normalization and coarea integrals are ordinary reference integrals. The analytic proofs require no numerical sampling. For a constant-potential check one may substitute the given Bessel tail directly in \eqref{eq:front}--\eqref{eq:inner}; for the exact ambiguity use the gain interpolation in Proposition~\ref{prop:fixed}. The minimax certificate requires only the class bounds, the fixed $m,h_0,\sigma$, the profile norms and the smooth bump in \eqref{eq:bump}: use \eqref{eq:wave-J}--\eqref{eq:wave-F} and the four-volume bound to verify \eqref{eq:all-scales}, then \eqref{eq:adaptive-kl}--\eqref{eq:risk-lower} and \eqref{eq:risk-upper}. No experimental data, numerical approximation to the PDE, or empirical precision estimates are used.

\section*{Declarations}
\noindent\textbf{Funding.} This research received no external funding.\\
\textbf{Conflicts of interest.} The author declares no conflicts of interest.\\
\textbf{Data availability.} All arguments are analytic. No datasets were generated or analyzed.\\
\textbf{AI assistance.} The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

\end{document}